\documentclass[10pt,a4paper]{article}
\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{multirow}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Spectral Filtering and Identifiability in Cross-Modal Representation Alignment},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\norm}[1]{\left\|#1\right\|}

\title{\textbf{Spectral Filtering and Identifiability in Cross-Modal\\Representation Alignment}}

\author{Jouni Helminen\thanks{Independent researcher, Finland. Reproducibility artifacts, experimental parameters, and machine-checked Lean~4.37.1 algebraic certificates are detailed in Section~\ref{sec:repro} and Appendix~\ref{app:lean}.}}

\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
Spectral analyses of the Platonic Representation Hypothesis (PRH) show that isotropically whitened
Joint-Embedding Predictive Architectures (JEPAs) recover the leading eigenspace of their positive-pair
kernel up to an orthogonal transformation~\cite{BalestrieroLeCun2026}, whereas under same-state pairs
the kernel degenerates to the identity and admits mutually orthogonal global minimizers with squared
Procrustes residual $2k$~\cite{XinLi2026}. We study when suppressing unstable spectral coordinates
improves cross-modal alignment and what information is sacrificed in doing so. First, we separate
fixed-frame chordal attenuation from globally optimized unit-sphere Procrustes error $E_{\mathrm{unit}}$,
prove the exact observable identity $E_{\mathrm{unit}}^2 = 2 - \frac{2}{N}\|\widehat{X}^\top\widehat{Y}\|_*$
and a sharp $1/m$ radial-projection Lipschitz bound, and exhibit two explicit counterexamples—including a
$4\times 4$ Walsh unequal-spectrum kernel pair where diffusion weighting raises $E_{\mathrm{unit}}$ from
$0$ to $\sqrt{2 - 18/\sqrt{85}} \approx 0.2182$. Across $300$ clustered finite worlds, hard largest-gap
isotropic truncation beats diffusion ($t=1$) on $E_{\mathrm{unit}}$ in all $300/300$ worlds ($0.0127$
vs.\ $0.0355$; isotropic $0.6830$), while diffusion retains higher mutual $5$-NN ($0.7030$ vs.\ $0.6843$) and within-cluster cosine fidelity; on $300$ smooth anisotropic $S^3$ heat-kernel
worlds without sharp block gaps, diffusion ($t=2$) beats rank-$\ge 2$ truncation on mean $E_{\mathrm{unit}}$
($0.0373$ vs.\ $0.0398$) and mean mutual $5$-NN ($0.9525$ vs.\ $0.9385$; simultaneous wins in $103/300$
worlds). Second, in matched-width pure text-only \texttt{SmolLM2-135M} adaptation evaluated against
\texttt{DINOv2}, \texttt{DINOv3}, and $10$-human \texttt{THINGS-EEG2} using debiased CKA and strictly
inductive retrieval, zero output initialization is unnecessary once the residual pathway is present
(\texttt{ResRand} $\approx$ \texttt{ResZero}), while an Epps--Pulley projected-normality variant leads
individual-subject EEG ($54.14\%$) and Zipf spectral regularization matches isotropic moment
regularization on debiased CKA and leads \texttt{DINOv3} retrieval ($27.5\%$). Third, a strictly
inductive $20$-split common-gallery $4\times 4$ alignment benchmark shows that naive thin-SVD Procrustes
suffers $5.7\text{--}9.3\,\mathrm{pp}$ null-space completion ranges, identifiable partial polar mapping
with active span conditioning improves clean vision-to-text alignment ($+1.6\text{--}4.3\,\mathrm{pp}$),
and spherical chordal kernel ridge regression on random or \texttt{k-means++} anchors—rather than active
selection—best aligns noisy scalp EEG. Ten underlying algebraic identities are formally checked across
six Lean~4.37.1 kernel configurations.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Platonic Representation Hypothesis (PRH)~\cite{Huh2024} proposes that capable neural networks trained
on distinct sensory modalities converge toward compatible internal representations of a shared world.
Balestriero and LeCun~\cite{BalestrieroLeCun2026} formalized a spectral mechanism for Joint-Embedding
Predictive Architectures (JEPAs): under hard second-moment covariance whitening, the optimal
$k$-dimensional representation spans the top-$k$ non-trivial eigenfunctions of the positive-pair Markov
kernel $K_m = D_m^{-1/2}\Pi_m D_m^{-1/2}$, so two modalities agree up to an orthogonal transformation
$Q \in O(k)$ whenever their positive-pair kernels share that leading eigenspace. Shortly afterward,
Xin Li~\cite{XinLi2026} proved that when positive pairs collapse to same-state views, $K_m$ restricts to
the identity on the $(d_z-1)$-dimensional centered state space (Lemma~1 of~\cite{XinLi2026}); whenever
$2k \le d_z - 1$, two global minimizers can occupy mutually orthogonal subspaces with maximum squared
Procrustes residual $2k$ (Proposition~1 of~\cite{XinLi2026}).

Between the idealized well-separated eigenspace of~\cite{BalestrieroLeCun2026} and the zero-gap limit
of~\cite{XinLi2026} lies the regime encountered in real representations: leading semantic directions carry
large eigenvalues, while higher-order tail modes decay smoothly or cluster tightly with small spectral
gaps. Hard whitening gives every retained coordinate equal variance, amplifying perturbations in
near-degenerate tail modes relative to stable leading modes—a phenomenon also noted in partial-whitening
shape metrics~\cite{Williams2021}. Yet suppressing tail modes is neither universally beneficial nor free
of trade-offs. This paper investigates the central question: \emph{when does spectral filtering improve
cross-modal representation geometry, what information is lost when tail modes are damped or truncated, and
which apparent alignment gains survive strict identifiability and causal controls?}

We organize our analysis around four contributions:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Separating fixed-frame attenuation, global Procrustes geometry, and spectral-filtering
    trade-offs (Section~\ref{sec:spectral}).} We state a fixed-frame chordal attenuation identity under
    block-isometric mismatch and explicitly contrast it with globally optimized unit-sphere Procrustes
    distance $E_{\mathrm{unit}}$ via two counterexamples: a global tail rotation where both methods achieve
    zero error, and a $4\times 4$ Walsh unequal-spectrum kernel pair where isotropic whitening has
    $E_{\mathrm{unit}}=0$ while diffusion weighting incurs $E_{\mathrm{unit}} = \sqrt{2-18/\sqrt{85}}
    \approx 0.2182$. We prove the exact observable identity
    $E_{\mathrm{unit}}^2 = 2 - \frac{2}{N}\|\widehat{X}^\top\widehat{Y}\|_*$ and a sharp $1/m$
    radial-projection Lipschitz bound, then compare isotropic whitening, diffusion-time sweeps
    $t \in [0, 3]$, and adaptive largest-gap isotropic truncation across both $300$ clustered worlds and
    $300$ smooth $S^3$ heat-kernel worlds.
  \item \textbf{Matched-width causal isolation in pure text-only neural adaptation (Section~\ref{sec:resid}).}
    Eliminating captioner supervision~\cite{BalestrieroLeCun2026}, we adapt \texttt{SmolLM2-135M}~\cite{Allal2025}
    solely on adjacent \texttt{WikiText-103}~\cite{Merity2016} paragraphs across eight strictly controlled
    architectures and three explicitly defined regularizers—isotropic moment regularization, an
    Epps--Pulley projected-normality variant inspired by SIGReg~\cite{BalestrieroLeCun2025LeJEPA}, and Zipf spectral
    regularization—evaluating against frozen \texttt{DINOv2}~\cite{Oquab2024}, \texttt{DINOv3}~\cite{Simeoni2025},
    and both group-average and $10$-individual-subject \texttt{THINGS-EEG2} recordings~\cite{Gifford2022}
    with debiased CKA~\cite{Kornblith2019,Murphy2024}, strictly inductive retrieval, and full post-hoc
    radial displacement curves.
  \item \textbf{Underdetermined Procrustes identifiability and strictly inductive common-gallery alignment
    (Section~\ref{sec:factorial}).} When the anchor count $K$ is smaller than the feature dimension, thin-SVD
    Procrustes~\cite{Schonemann1966} depends arbitrarily on its null-space completion, and when $d_x > d_y$
    the cross-covariance SVD does not solve least-squares Stiefel Procrustes. Across $20$ repeated outer
    splits with an identical $60$-concept held-out gallery and four zero-target-peek anchor selectors
    crossed with four alignment maps (partial polar, full SVD with completion spread, ridge regression, and
    spherical chordal Gaussian kernel ridge regression), we quantify completion instability and separate
    clean vision-to-text conditioning from noisy EEG regularization.
  \item \textbf{Reproducibility and six-kernel Lean~4.37.1 verification (Section~\ref{sec:repro} and
    Appendix~\ref{app:lean}).} Ten discrete algebraic theorems—including Xin Li's $2k$ residual, the
    centered Walsh--Hadamard witness, the $4\times 4$ unequal-spectrum counterexample, and the sharp $1/m$
    radial-projection identity—are machine-checked without external libraries across six independent
    Lean~4.37.1 kernel configurations, with exact boundaries between formalized algebra and analytic or
    empirical statements documented explicitly.
\end{enumerate}

\section{Spectral Filtering, Counterexamples, and the Clustered--Smooth Trade-Off}\label{sec:spectral}

\subsection{Population spectral embeddings and same-state degeneracy}
Consider a finite state space $\{1,\dots,N\}$ with symmetric positive-pair joint distributions
$\Pi_1, \Pi_2 \in \R_{\ge 0}^{N\times N}$ ($\sum_{a,b} \Pi_m(a,b)=1$) and strictly positive marginals
$p_m(a) = \sum_b \Pi_m(a,b) > 0$ ($D_m = \operatorname{diag}(p_m)$) for modalities $m \in \{1, 2\}$. The
symmetric normalized Markov kernel is
\begin{equation}\label{eq:kernel}
  K_m \;=\; D_m^{-1/2}\Pi_m D_m^{-1/2},
\end{equation}
whose trivial eigenpair is $(\mu_0^{(m)}, v_0^{(m)}) = (1, \sqrt{p_m})$. Let
$1 > \mu_1^{(m)} \ge \mu_2^{(m)} \ge \dots \ge \mu_k^{(m)} > 0$ be the $k$ leading non-trivial
eigenvalues of $K_m$ with orthonormal eigenvectors $v_1^{(m)}, \dots, v_k^{(m)} \in \R^N$. We compare
three families of population coordinates:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Isotropic whitened embedding~\cite{BalestrieroLeCun2026}:}
    $[\Phi_m^{\mathrm{iso}}(a)]_i = v_i^{(m)}(a)/\sqrt{p_m(a)}$ ($i=1,\dots,k$), which satisfies
    $\sum_a p_m(a)\Phi_m^{\mathrm{iso}}(a)=0$ and $\operatorname{Cov}_{p_m}(\Phi_m^{\mathrm{iso}})=I_k$.
  \item \textbf{Diffusion-map embedding at time $t > 0$~\cite{CoifmanLafon2006}:}
    $[\Phi_m^{\mathrm{diff},t}(a)]_i = (\mu_i^{(m)})^t\,v_i^{(m)}(a)/\sqrt{p_m(a)}$ ($i=1,\dots,k$),
    whose population covariance is $\operatorname{diag}((\mu_1^{(m)})^{2t},\dots,(\mu_k^{(m)})^{2t})$.
    (Note that the Zipf spectral regularizer studied in Section~\ref{sec:resid} is a related practical
    spectral-reweighting heuristic, not an exact population equivalent of diffusion maps.)
  \item \textbf{Largest-gap isotropic truncation:} Choose $r = \arg\max_{1 \le j \le k}(\mu_j^{(1)} - \mu_{j+1}^{(1)})$
    from the source spectrum alone and retain the ordinary isotropic coordinates $i=1,\dots,r$ in $\R^r$.
    Unlike diffusion weighting, truncation alters the embedding dimension from $k$ to $r$.
\end{itemize}

In the same-state positive-pair limit ($K_m = I$ on the centered $(d_z-1)$-dimensional space), every
orthonormal $k$-frame is a global minimizer of hard-whitened JEPA~\cite[Lemma~1]{XinLi2026}. Nonuniqueness
occurs whenever $k < d_z - 1$, and mutually orthogonal minimizers exist whenever $2k \le d_z - 1$. For
any general marginal $D = \operatorname{diag}(p)$ and whitened frames $A^\top D A = B^\top D B = I_k$,
the optimal orthogonal Procrustes residual equals
\begin{equation}\label{eq:xinli-gen}
  \min_{Q \in O(k)} \norm{D^{1/2}(A Q - B)}_F^2 \;=\; 2k - 2\norm{A^\top D B}_*,
\end{equation}
which attains its maximum $2k$ precisely when $A^\top D B = 0$~\cite[Proposition~1]{XinLi2026}. Under
the uniform marginal specialization $p_a = 1/d_z$, Eq.~\eqref{eq:xinli-gen} becomes
$\min_{Q\in O(k)}\frac{1}{d_z}\norm{AQ - B}_F^2 = 2k$. Appendix~\ref{app:lean} formalizes the exact
integer-scaled residual identity for arbitrary $n, k$ (Theorem~A.1) and constructs a zero-mean
$8\times 2$ Walsh--Hadamard witness (Theorem~A.2).

\subsection{Fixed-frame attenuation, counterexamples, and exact unit-sphere bounds}
To eliminate uniform rescaling artifacts when comparing embeddings of different spectral norms, we
evaluate \emph{centered unit-sphere Procrustes error} on $S^{k-1}$ assuming every centered row is nonzero
(zero rows are mapped to $0$ in software and never occur in the experiments below):
\begin{equation}\label{eq:unit-proc}
  X_c := X - \mathbf{1}\bar{x}^\top, \qquad
  \widehat{X}_a := \frac{(X_c)_a}{\norm{(X_c)_a}_2} \in S^{k-1}, \qquad
  E_{\mathrm{unit}}(X, Y) := \min_{Q \in O(k)} \sqrt{\frac{1}{N}\sum_{a=1}^N \norm{\widehat{X}_a Q - \widehat{Y}_a}_2^2}.
\end{equation}
We first separate what pointwise block weighting proves in a \emph{fixed} coordinate frame from what holds
after global orthogonal optimization over $O(k)$.

\begin{samepage}
\begin{proposition}[Fixed-frame chordal attenuation under block-isometric tail mismatch]\label{prop:fixed-frame}
Let $x, y \in \R^k$ be two already-centered, nonzero corresponding state vectors in a fixed coordinate
frame decomposing into orthogonal blocks $x = (u_1, u_2)$ and $y = (u_1, R u_2)$, where
$R \in O(k-r)$, $R_1 = \norm{u_1}_2^2 > 0$, $R_2 = \norm{u_2}_2^2 > 0$, and
$\langle u_2, R u_2\rangle = R_2 \cos\theta$ with $\cos\theta < 1$. Applying identical block weights
$(\mu_1 I_r, \mu_2 I_{k-r})$ with $\mu_1 > \mu_2 > 0$ to both vectors and projecting onto $S^{k-1}$ gives
\begin{equation}\label{eq:fixed-frame-err}
  d_{\mathrm{iso}}^2(\theta) = \frac{2(1-\cos\theta)R_2}{R_1 + R_2}, \qquad
  d_{\mathrm{diff}}^2(\theta) = \frac{2(1-\cos\theta)\mu_2^2 R_2}{\mu_1^2 R_1 + \mu_2^2 R_2},
\end{equation}
and therefore the strictly greater-than-one, $\theta$-independent ratio
\begin{equation}\label{eq:fixed-frame-ratio}
  \frac{d_{\mathrm{iso}}^2(\theta)}{d_{\mathrm{diff}}^2(\theta)}
  \;=\; \frac{\mu_1^2 R_1 + \mu_2^2 R_2}{\mu_2^2(R_1 + R_2)}
  \;=\; 1 + \frac{R_1}{R_1 + R_2}\!\left(\frac{\mu_1^2}{\mu_2^2} - 1\right) \;>\; 1.
\end{equation}
\end{proposition}
\end{samepage}

\paragraph{Crucial distinction and two counterexamples.}
Proposition~\ref{prop:fixed-frame} (cleared-denominator integer identities verified in Appendix~\ref{app:lean},
Theorems~A.3--A.4) governs pointwise fixed-frame distances under identical block weights; it makes
\emph{no} universal ordering claim for the globally optimized Procrustes distance $E_{\mathrm{unit}}$. Two
explicit counterexamples demonstrate why:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Global tail rotation counterexample:} If every row obeys the model of
    Proposition~\ref{prop:fixed-frame} with the \emph{same} orthogonal tail rotation $R$, then
    $Y = X\operatorname{blkdiag}(I_r, R)$. Because centering, row normalization, and block-constant
    weighting commute with $\operatorname{blkdiag}(I_r, R)$, optimal alignment recovers
    $E_{\mathrm{unit}}^{\mathrm{iso}} = E_{\mathrm{unit}}^{\mathrm{diff}} = 0$ (verified numerically
    at $9.07\times 10^{-16}$ and $4.32\times 10^{-16}$) despite strictly positive fixed-frame errors in
    Eq.~\eqref{eq:fixed-frame-err}.
  \item \emph{Exact $4\times 4$ Walsh unequal-spectrum counterexample (Lean Theorem~A.9):} Let $H$ be the
    normalized $4\times 4$ Walsh--Hadamard matrix with constant first column, and define
    $K_1 = H\operatorname{diag}(1, 0.4, 0.2, 0.05)H^\top$ and
    $K_2 = H\operatorname{diag}(1, 0.4, 0.1, 0.05)H^\top$. Both are strictly positive symmetric stochastic
    kernels with uniform marginal and \emph{identical} eigenvectors. At $k=2$, isotropic whitening yields
    $E_{\mathrm{unit}}^{\mathrm{iso}} = 0$, whereas diffusion weighting scales the two coordinates
    differently ($(2,1)$ vs.\ $(4,1)$ up to sign), producing
    $E_{\mathrm{unit}}^{\mathrm{diff}} = \sqrt{2 - 18/\sqrt{85}} \approx 0.218234 > 0$.
\end{enumerate}

To analyze the quantity actually measured by $E_{\mathrm{unit}}$, we prove an exact observable identity
and a sharp radial-projection bound connecting $E_{\mathrm{unit}}$ directly to centered Euclidean
perturbation.

\begin{proposition}[Exact unit-sphere observable identity and sharp $1/m$ Lipschitz bound]\label{prop:unit-lipschitz}
For any centered matrices $X_c, Y_c \in \R^{N\times k}$ with nonzero rows $\widehat{X}_a, \widehat{Y}_a \in S^{k-1}$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Exact nuclear-norm identity:}
    \begin{equation}\label{eq:unit-nuclear}
      E_{\mathrm{unit}}(X, Y)^2 \;=\; 2 - \frac{2}{N}\norm{\widehat{X}^\top \widehat{Y}}_*.
    \end{equation}
  \item \emph{Exact radial-projection identity and sharp Lipschitz bound:} For any nonzero vectors
    $u, v \in \R^k$ with norms $a = \norm{u}_2$, $b = \norm{v}_2$,
    \begin{equation}\label{eq:radial-exact}
      \norm{\frac{u}{a} - \frac{v}{b}}_2^2
      \;=\; \frac{\norm{u - v}_2^2 - (a - b)^2}{a b}
      \;\le\; \frac{\norm{u - v}_2^2}{a b}.
    \end{equation}
    Consequently, if $\min_a \sqrt{\norm{(X_c)_a}_2\norm{(Y_c)_a}_2} \ge m > 0$, then for every
    $Q \in O(k)$,
    \begin{equation}\label{eq:unit-lip}
      E_{\mathrm{unit}}(X, Y) \;\le\; \frac{1}{m\sqrt{N}}\norm{X_c Q - Y_c}_F,
    \end{equation}
    tightening the naive triangle-inequality constant $2/m$ to the sharp constant $1/m$ (attained when
    $a = b = m$).
\end{enumerate}
\end{proposition}
\begin{proof}
Expanding $\frac{1}{N}\sum_{a=1}^N \norm{\widehat{X}_a Q - \widehat{Y}_a}_2^2 = 2 - \frac{2}{N}\operatorname{tr}(Q^\top \widehat{X}^\top\widehat{Y})$
and maximizing the trace over $Q \in O(k)$ via the SVD of $\widehat{X}^\top\widehat{Y}$~\cite{Schonemann1966}
proves~\eqref{eq:unit-nuclear}. For~\eqref{eq:radial-exact},
$a b\norm{u/a - v/b}_2^2 = 2ab - 2\langle u,v\rangle = (a^2 + b^2 - 2\langle u,v\rangle) - (a-b)^2 = \norm{u-v}_2^2 - (a-b)^2 \le \norm{u-v}_2^2$
(formalized over $\Z$ in arbitrary dimension as Lean Theorem~A.10). Summing over $a=1,\dots,N$ with
$u = (X_c)_a Q$ (which preserves $\norm{u}_2 = \norm{(X_c)_a}_2$) and $v = (Y_c)_a$ gives~\eqref{eq:unit-lip}.
\end{proof}

Combining~\eqref{eq:unit-lip} with the Davis--Kahan / Yu--Wang--Samworth subspace perturbation
bounds~\cite{DavisKahan1970,YuWangSamworth2015} clarifies the mechanism of spectral filtering without
overclaiming: an individual interior eigenvector $v_j$ requires two-sided separation
$g_j = \min(\mu_{j-1}-\mu_j, \mu_j-\mu_{j+1})$ to resist rotation under $\Delta K$, and when
$\|\Delta K\|_2 / g_j \gg 1$ (as in tail modes), Davis--Kahan gives an upper bound rather than an exact
proportionality. Writing $X_c Q - Y_c$ across leading ($r$) and tail ($k-r$) blocks shows that spectral
weighting $(\mu_j)^t$ attenuates the tail contribution to $\|X_c Q - Y_c\|_F$ at the cost of sensitivity
to eigenvalue mismatch $(\mu_j^{(1)})^t - (\mu_j^{(2)})^t$ (as in the Walsh counterexample) and reduced
minimum row norm $m$ if excessive $t$ collapses distinct states.

\subsection{Empirical trade-off across 300 clustered and 300 smooth worlds}
We test these predictions across two $300$-world benchmarks ($k=8$):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Suite~1A (Clustered block worlds, $300$ worlds):} $N \in \{24,\dots,47\}$, $C \in \{3,4,5\}$
    clusters (intra-cluster weight $1.0$, inter-cluster weight $0.08$, edge jitter $\mathrm{Unif}[0, 0.05]$).
    Modality~2 applies marginal-matched noise $\Pi_2 = (1-\varepsilon)\Pi_1 + \varepsilon N_{\mathrm{noise}}$
    with $\varepsilon \sim 10^{\mathrm{Unif}(-1.5, -0.4)}$, iterated to Sinkhorn marginal tolerance
    $< 10^{-12}$ (achieved max discrepancy $9.96\times 10^{-13}$; eigenvalues never hit the zero floor).
  \item \textbf{Suite~1B (Smooth anisotropic $S^3$ heat-kernel worlds, $300$ worlds):} $N \in \{32,\dots,55\}$
    points sampled uniformly on $S^3 \subset \R^4$, scaled by fixed anisotropic axis weights
    $(1.0, 0.78, 0.55, 0.35)$ so eigenvalues decay smoothly without a sharp block jump, with Gaussian
    heat affinity $W_{ab} = \exp(-\norm{x_a - x_b}_2^2 / (2\sigma^2))$ ($\sigma \sim \mathrm{Unif}[0.55, 0.90]$)
    and Sinkhorn-matched noise $\varepsilon \sim 10^{\mathrm{Unif}(-1.5, -0.5)}$. Because an unrestricted
    largest gap often picks $r = 1$ (collapsing $S^{r-1}$ to two signs in $177/300$ worlds), we enforce
    a minimum sphere dimension $r = \max(2, \arg\max_{1 \le j \le k}(\mu_j - \mu_{j+1}))$ in Suite~1B
    (mean selected rank $2.04$).
\end{itemize}
Across Suite~1A, Eq.~\eqref{eq:unit-nuclear} holds to $2.02\times 10^{-13}$, and both the archived
Suite~1A $t=1$ check and an independent check of the sharp $1/m$ bound Eq.~\eqref{eq:unit-lip} across
all $300$ worlds of Suite~1B ($t \in \{0, 0.5, 1, 2\}$) show $0.0$ violations. Table~\ref{tab:worlds} and Figure~\ref{fig:spectral} report the full diffusion-time
sweep alongside largest-gap isotropic truncation, stratified spectral gaps, within-cluster geometry, and
underdetermined retrieval.

\begin{table}[t]
\centering
\caption{\textbf{Spectral-filtering trade-off across $300$ clustered worlds (Suite~1A) and $300$ smooth
$S^3$ heat-kernel worlds (Suite~1B), $k=8$.} Largest-gap isotropic truncation selects
$r=\arg\max_j(\mu_j-\mu_{j+1})$ from the source spectrum alone in Suite~1A (mean $r=2.89$), and enforces
the minimum sphere dimension $r=\max(2,\arg\max_j(\mu_j-\mu_{j+1}))$ in Suite~1B (floor active in
$177/300$ worlds; mean $r=2.04$). Suite~1A underdetermined retrieval ($n=6$ anchors) exposes large
$5$-completion spread under naive thin-SVD Procrustes ($13.26\,\mathrm{pp}$ iso, $9.96\,\mathrm{pp}$
diff) compared with identifiable partial polar.}
\label{tab:worlds}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccc|cc|cc@{}}
\toprule
 & \multicolumn{4}{c|}{\textbf{Suite 1A: Clustered ($300$ worlds)}} & \multicolumn{2}{c|}{\textbf{Suite 1B: Smooth $S^3$}} & \multicolumn{2}{c}{\textbf{Suite 1A Retrieval}} \\
\cmidrule(lr){2-5}\cmidrule(lr){6-7}\cmidrule(lr){8-9}
Spectral Filter & $E_{\mathrm{unit}}\downarrow$ & m5NN $\uparrow$ & Glob.\ cos & Within-cl.\ cos & $E_{\mathrm{unit}}\downarrow$ & m5NN $\uparrow$ & $n=6$ PP (SVD) & $n=12$ PP \\
\midrule
Isotropic ($t=0.0$) & $0.6830$ & $0.5186$ & $0.5783$ & $0.3292$ & $0.2053$ & $0.8691$ & $19.05\%$ ($15.25\%$) & $36.62\%$ \\
Diffusion $t=0.25$ & $0.3798$ & $0.6987$ & $0.9730$ & $0.3418$ & --- & --- & --- & --- \\
Diffusion $t=0.50$ & $0.1688$ & $0.7021$ & $0.9983$ & $0.3490$ & $0.1206$ & $0.9339$ & --- & --- \\
\textbf{Diffusion $t=1.0$} & $0.0355$ & $\mathbf{0.7030}$ & $0.9996$ & $\mathbf{0.3525}$ & $0.0668$ & $\mathbf{0.9533}$ & $19.61\%$ ($19.60\%$) & $\mathbf{37.98\%}$ \\
Diffusion $t=1.5$ & $0.0159$ & $0.6857$ & $0.9996$ & $0.3234$ & --- & --- & --- & --- \\
\textbf{Diffusion $t=2.0$} & $0.0150$ & $0.6851$ & $0.9995$ & $0.3231$ & $\mathbf{0.0373}$ & $0.9525$ & --- & --- \\
Diffusion $t=3.0$ & $0.0170$ & $0.6847$ & $0.9992$ & $0.3245$ & --- & --- & --- & --- \\
\midrule
\textbf{Largest-Gap Trunc.} & $\mathbf{0.0127}$ & $0.6843$ & $\mathbf{0.9997}$ & $0.3235$ & $0.0398$ & $0.9385$ & $\mathbf{24.23\%}$ ($24.23\%$) & $31.32\%$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
  \begin{axis}[
    name=leftplot,
    width=0.45\textwidth,
    height=4.8cm,
    ymode=log,
    xlabel={Eigenmode index $j$},
    ylabel={Mean forward gap $\mu_j - \mu_{j+1}$ (log)},
    xmin=0.7, xmax=8.3,
    ymin=3e-4, ymax=1.2,
    xtick={1,2,3,4,5,6,7,8},
    ymajorgrids=true,
    grid style={dashed,gray!30},
    legend style={at={(0.5,-0.32)},anchor=north,legend columns=1,font=\scriptsize,fill=white,fill opacity=0.95},
    title={\footnotesize (a) Stratified Forward Gaps ($C \in \{3,4,5\}$)},
    label style={font=\footnotesize},
    tick label style={font=\scriptsize},
  ]
    \addplot[thick,mark=*,blue!75!black] coordinates {
      (1,0.0078) (2,0.7333) (3,0.0008) (4,0.0006) (5,0.0006) (6,0.0005) (7,0.0005) (8,0.0005)
    };
    \addlegendentry{$C=3$ ($125$ worlds)}

    \addplot[thick,mark=square*,red!75!black,dashed] coordinates {
      (1,0.0091) (2,0.0085) (3,0.6686) (4,0.0010) (5,0.0008) (6,0.0007) (7,0.0006) (8,0.0007)
    };
    \addlegendentry{$C=4$ ($84$ worlds)}

    \addplot[thick,mark=triangle*,teal!75!black,dotted] coordinates {
      (1,0.0096) (2,0.0080) (3,0.0091) (4,0.6126) (5,0.0013) (6,0.0010) (7,0.0009) (8,0.0008)
    };
    \addlegendentry{$C=5$ ($91$ worlds)}
  \end{axis}

  \begin{axis}[
    at={(leftplot.east)}, anchor=west, xshift=1.25cm,
    width=0.45\textwidth,
    height=4.8cm,
    xlabel={Eigenmode index $j$},
    ylabel={Mean $|\langle v_j^{(1)}, v_j^{(2)}\rangle|$},
    xmin=0.7, xmax=8.3,
    ymin=0.1, ymax=1.0,
    xtick={1,2,3,4,5,6,7,8},
    ymajorgrids=true,
    grid style={dashed,gray!30},
    legend style={at={(0.5,-0.32)},anchor=north,legend columns=1,font=\scriptsize,fill=white,fill opacity=0.95},
    title={\footnotesize (b) Per-Mode Eigenvector Alignment},
    label style={font=\footnotesize},
    tick label style={font=\scriptsize},
  ]
    \addplot[thick,mark=*,blue!75!black] coordinates {
      (1,0.8897) (2,0.8897) (3,0.3511) (4,0.2956) (5,0.2376) (6,0.2267) (7,0.2075) (8,0.2040)
    };
    \addlegendentry{$C=3$ (cut at $j=2$)}

    \addplot[thick,mark=square*,red!75!black,dashed] coordinates {
      (1,0.8457) (2,0.7957) (3,0.9176) (4,0.4587) (5,0.3117) (6,0.2635) (7,0.2426) (8,0.2318)
    };
    \addlegendentry{$C=4$ (cut at $j=3$)}

    \addplot[thick,mark=triangle*,teal!75!black,dotted] coordinates {
      (1,0.8713) (2,0.7683) (3,0.7343) (4,0.8125) (5,0.4634) (6,0.3751) (7,0.2630) (8,0.3010)
    };
    \addlegendentry{$C=5$ (cut at $j=4$)}
  \end{axis}
\end{tikzpicture}
\caption{\textbf{Stratified spectral-gap structure across $300$ clustered worlds (Suite~1A).}
\textbf{(a)}~Log-scale forward gaps peak sharply at index $j = C - 1$ ($0.733, 0.669, 0.613$), whereas
two-sided interior gaps stay $\le 0.0096$ and tail modes ($j \ge C$) collapse to $\le 0.0013$.
\textbf{(b)}~Per-mode eigenvector alignment $|\langle v_j^{(1)}, v_j^{(2)}\rangle|$ drops abruptly across
$j = C - 1$, from $0.73\text{--}0.92$ on cluster-separating modes to $0.20\text{--}0.46$ in the tail.}
\label{fig:spectral}
\end{figure}

\paragraph{What the two regimes reveal.}
Table~\ref{tab:worlds} and Figure~\ref{fig:spectral} replace a blanket preference for diffusion weighting
with a sharper structural trade-off:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Sharp block gaps favor truncation on $E_{\mathrm{unit}}$, but sacrifice fine local geometry.}
    In Suite~1A, the largest spectral gap selects the exact planted rank $r = C - 1$ in every world. Hard
    largest-gap truncation beats diffusion ($t=1$) on $E_{\mathrm{unit}}$ in all $300/300$ worlds
    ($0.0127$ vs.\ $0.0355$, compared to isotropic $0.6830$) and leads $n=6$ retrieval ($24.23\%$ vs.\
    $19.61\%$). However, nearly all of the $0.9996\text{--}0.9997$ global cosine correlation reflects coarse
    inter-cluster separation: within-cluster pairwise cosine correlation is $0.3292$ (isotropic), rises to
    $0.3525$ under diffusion $t=1$, and drops back to $0.3235$ under truncation. Likewise, diffusion $t=1$
    retains higher mutual $5$-NN ($0.7030$ vs.\ $0.6843$, winning $58.7\%$ of worlds) and higher $n=12$
    retrieval ($37.98\%$ vs.\ $31.32\%$) because it damps rather than deletes within-cluster directions.
  \item \emph{Smooth spectra favor continuous diffusion on mean metrics.} On Suite~1B's smooth anisotropic
    $S^3$ heat kernels (no planted block partition), diffusion $t=1$ beats rank-$\ge 2$ truncation on
    mutual $5$-NN in $64.3\%$ of worlds ($0.9533$ vs.\ $0.9385$, while incurring higher $E_{\mathrm{unit}}
    = 0.0668$ vs.\ $0.0398$), and diffusion $t=2$ improves \emph{mean} performance simultaneously on both
    $E_{\mathrm{unit}}$ ($0.0373$ vs.\ $0.0398$) and mutual $5$-NN ($0.9525$ vs.\ $0.9385$), beating
    truncation on both metrics concurrently in $103/300$ individual worlds.
  \item \emph{Completion instability confounds underdetermined retrieval.} At $n=6 < k=8$ in Suite~1A,
    naive thin-SVD Procrustes exhibits a $13.26\,\mathrm{pp}$ mean R@1 spread across five random valid
    null-space completions for isotropic embeddings ($9.96\,\mathrm{pp}$ for diffusion). Switching to the
    uniquely defined partial polar factor $Q_{\mathrm{part}} = U_{[:,:r]}V_{[:,:r]}^\top$ removes this
    ambiguity and raises isotropic $n=6$ R@1 from $15.25\%$ to $19.05\%$, nearly closing the gap to
    diffusion ($19.61\%$; ridge scores $19.00\%$ iso, $12.50\%$ diff, $12.98\%$ trunc).
\end{enumerate}

\section{Matched-Width Pure Text-Only Adaptation and Displacement Controls}\label{sec:resid}

\subsection{Controlled architectures, explicit objectives, and separated evaluation protocols}
As Balestriero and LeCun observe~\cite{BalestrieroLeCun2026}, their $109\mathrm{M}$ text-JEPA benchmark
relies on Recap-DataComp captions generated by a CLIP-based vision-language model, whereas text-only
paraphrases yield substantially lower visual alignment. To evaluate text-only adaptation without visual
captioners—and to separate architecture from regularizer—we adapt pretrained
\texttt{SmolLM2-135M}~\cite{Allal2025} ($d=576$) exclusively on $12{,}000$ adjacent-paragraph pairs drawn
from the first $6{,}000$ multi-paragraph articles of \texttt{Salesforce/wikitext}
(\texttt{wikitext-103-raw-v1} train split~\cite{Merity2016}: non-heading paragraphs with $\ge 18$ words,
truncated to $420$ characters, up to $3$ adjacent pairs per article, randomly trimmed to $55\%\text{--}90\%$
word spans with $15\%$ independent word drop). In
every adapted arm, the top four transformer layers, final layer norm, and any projector are trained for
$240$ steps (batch size $48$, AdamW, cosine LR $2\times 10^{-4} \to 10^{-5}$, weight decay $10^{-2}$,
gradient clip $1.0$, BF16 autocast) across two independent random seeds ($1913, 2026$).

\paragraph{Eight matched-width architectural and regularizer arms.}
To resolve confounding between projector width, parameter count, layer normalization, skip connections,
and zero output initialization, we compare eight arms:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
  \item[\textbf{0.}] \texttt{Raw SmolLM2-135M}: untouched pretrained backbone ($d=576$, $0$ projector params).
  \item[\textbf{1.}] \texttt{Narrow 256-D Fresh MLP + IsoMoment}: $\R^{576}\to\R^{256}\to\R^{256}$ GELU MLP ($213{,}504$ params, no skip).
  \item[\textbf{2.}] \texttt{Matched 576-D Fresh MLP + IsoMoment}: $\mathrm{LN}\to\R^{1152}\to\mathrm{GELU}\to\R^{576}$ ($1{,}329{,}984$ params, random init, no skip).
  \item[\textbf{3.}] \texttt{Matched 576-D ResRand + IsoMoment}: $h + g\,W_2\mathrm{GELU}(W_1\mathrm{LN}(h))$ ($1{,}329{,}985$ params, $g^{(0)}=0.25$, random $W_2$ init).
  \item[\textbf{4.}] \texttt{Matched 576-D ResZero + IsoMoment}: identical to Arm~3 except $W_2^{(0)} = 0$ (exact identity at step~$0$).
  \item[\textbf{5.}] \texttt{Matched 576-D ResZero + Epps--Pulley Variant}: identical to Arm~4 with our projected-normality Epps--Pulley regularizer.
  \item[\textbf{6.}] \texttt{Matched 576-D ResZero + ZipfSpectral}: identical to Arm~4 with Zipf spectral regularization.
  \item[\textbf{7.}] \texttt{Backbone-Only + IsoMoment}: top-$4$ layers adapted directly in native $\R^{576}$ with no projector ($0$ projector params).
\end{enumerate}

\paragraph{Explicit implemented loss definitions.}
Let $Z_1, Z_2 \in \R^{B\times d}$ ($B=48$) denote the two adapted views with view-invariance MSE
$\mathcal{L}_{\mathrm{inv}} = \frac{1}{B d}\norm{Z_1 - Z_2}_F^2$, per-view centered matrix
$\tilde{Z}_m = Z_m - \mathbf{1}\bar{z}_m^\top$, and sample covariance
$C_m = \frac{1}{B-1}\tilde{Z}_m^\top\tilde{Z}_m$ (rank $\le 47$). The exact implemented objectives are:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Isotropic Moment Regularization (\texttt{IsoMoment}):}
    $\mathcal{L}_{\mathrm{inv}} + 0.25(\mathcal{R}_{\mathrm{iso}}(Z_1) + \mathcal{R}_{\mathrm{iso}}(Z_2))$.
    With clamped diagonal variance $\tilde{c}_{jj} = \max(C_{jj}, 10^{-6})$, standardized entries
    $\hat{Z}_{bj} = \tilde{Z}_{bj}/\sqrt{\tilde{c}_{jj}}$, and sample kurtosis
    $\operatorname{kurt}_j = \frac{1}{B}\sum_{b=1}^B \hat{Z}_{bj}^4$,
    \begin{equation*}
      \mathcal{R}_{\mathrm{iso}}(Z) = \operatorname{mean}(\bar{z}^2) + \operatorname{mean}(\tilde{c}_{jj} - 1 - \log \tilde{c}_{jj}) + \frac{0.5}{d}\sum_{i\neq j} C_{ij}^2 + 0.02\,\operatorname{mean}\!\big((\operatorname{kurt}_j - 3)^2\big).
    \end{equation*}
    Because $B=48 < d$, exact $C_m = I_d$ is infeasible and the unavoidable off-diagonal floor depends on width $d$.
  \item \emph{Epps--Pulley Projected-Normality Variant (\texttt{EppsPulleySIGReg}, inspired by~\cite{BalestrieroLeCun2025LeJEPA}):}
    $\mathcal{L}_{\mathrm{inv}} + 0.25\,\mathcal{L}_{\mathrm{EP}}(Z_{\mathrm{cat}})$ evaluated on the
    concatenated unstandardized batch $Z_{\mathrm{cat}} = [Z_1; Z_2] \in \R^{2B \times d}$ projected onto
    $64$ random unit directions $u_\ell \in S^{d-1}$, minimizing the mean over $\ell$ of
    $\sum_{q=1}^{12} w_q\,|\hat{\varphi}_\ell(t_q) - e^{-t_q^2/2}|^2$ on $12$ uniform nodes
    $t_q \in [0.25, 3.0]$ with normalized Gaussian weights $w_q \propto e^{-t_q^2/2}$. (This is a genuine
    projected-normality variant, distinct from LeJEPA's $17$-node $[-5, 5]$ trapezoidal quadrature schedule
    and weighting.)
  \item \emph{Zipf Spectral Regularization (\texttt{ZipfSpectral}):}
    $\mathcal{L}_{\mathrm{inv}} + 0.20(\mathcal{R}_{\mathrm{zipf}}(Z_1) + \mathcal{R}_{\mathrm{zipf}}(Z_2))$,
    computed from the top $m = B - 2 = 46$ eigenvalues $\lambda_j$ of the regularized Gram matrix
    $\frac{1}{B-1}\tilde{Z}\tilde{Z}^\top + 10^{-5}I_B$ against $\tau_j \propto j^{-1}$
    ($\sum_{j=1}^m \tau_j = d$):
    \begin{equation*}
    \begin{aligned}
      \mathcal{R}_{\mathrm{zipf}}(Z) &= \operatorname{mean}(\bar{z}^2) + \operatorname{mean}\!\big(\mathrm{ReLU}(\log\tfrac{\tau_j}{\lambda_j})^2\big)
      + 0.25\,\operatorname{mean}\!\big(\mathrm{ReLU}(\log\tfrac{\lambda_j}{2.5\tau_j})^2\big) \\
      &\quad + 0.5\,\mathrm{ReLU}\!\big(\log\tfrac{\lambda_1}{25\lambda_2}\big)^2 + 0.35\Big(\frac{1}{d}\sum_{j=1}^m\lambda_j - 1\Big)^2.
    \end{aligned}
    \end{equation*}
\end{itemize}

\paragraph{Separated evaluation protocols and target provenance.}
Each text arm encodes the $200$ development concepts (\texttt{word: definition}) from the derivative
\texttt{THINGS-EEG2} zero-shot re-split (\nolinkurl{Emulated-Inc/things-eeg-zero-shot-concepts}, derived
from~\cite{Gifford2022} with repeat averaging applied, using THINGSplus visual stimuli~\cite{Stoinski2023}).
We evaluate against three frozen modalities:
(i)~precomputed \texttt{DINOv2 ViT-S/14} ($384$-D CLS token)~\cite{Oquab2024},
(ii)~\texttt{DINOv3 ViT-B/16} (\nolinkurl{timm/vit_base_patch16_dinov3.lvd1689m}, snapshot
\texttt{c6a5fb7d}, $768$-D, loaded strictly with $0$ missing/unexpected keys on exact
\nolinkurl{images/<concept>.jpg} lookups for all $200/200$ concepts; distinct from the larger
ViT-L/H+/7B models in~\cite{BalestrieroLeCun2026})~\cite{Simeoni2025}, and
(iii)~$10$-human \texttt{THINGS-EEG2} evoked scalp potentials ($17$ channels $\times$ $25$ timepoints,
$425$-D), evaluated both as the $10$-subject group average and separately for each of the $10$ individual
participants. Protocols are strictly separated:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Fit-free alignment:} Debiased linear CKA using unbiased HSIC~\cite{Song2012,Murphy2024}
    (removing the severe $d/N$ positive bias of standard CKA~\cite{Kornblith2019} when $d=576, N=200$),
    alongside standard CKA, $200$-permutation $p$-values (computed on raw \texttt{SmolLM2-135M} against
    \texttt{DINOv2} and group EEG; both $p = 0.0050$), and mutual $10$-NN overlap.
  \item \emph{Strictly inductive few-pair retrieval:} $10$ concept splits ($128$ train / $72$ held-out;
    means computed strictly on the $128$ training concepts) evaluated via identifiable partial polar and
    ridge regression ($\lambda = 0.5$), plus $5$ independent Gaussian noise draws ($0.85\times$ signal SD)
    on group EEG (referred to strictly as synthetic additive-noise EEG).
  \item \emph{Inductive $5$-category decoding ($K=10$):} $20$ concept splits for group-average EEG and
    $10$ concept splits per participant for individual-subject EEG across the $39$ labeled concepts in
    five categories (\texttt{food}:~$15$, \texttt{animal}:~$9$, \texttt{musical instrument}:~$6$,
    \texttt{tool}:~$5$, \texttt{clothing}:~$4$; $2$ anchors/class), fitting ordinary linear ridge
    regression ($\lambda = 0.5$) from train-centered row-normalized EEG to text embeddings and classifying
    each test prediction by nearest class-mean text prototype (the same ridge estimator is used for the
    anchor-pairing permutation null, yielding $16.7\%\text{--}18.6\%$).
\end{itemize}

\subsection{Results: residual pathway preservation, unbiased CKA, and radial displacement curves}
Tables~\ref{tab:smollm2-vis} and~\ref{tab:smollm2-eeg} summarize all eight arms (single deterministic
evaluation for untouched Arm~0; $2$-seed means for adapted Arms~1--7, with seed SDs $\le 0.0034$ on
visual dCKA and $\le 0.68\%$ on individual-subject EEG); Table~\ref{tab:radial} reports the full
post-hoc radial displacement sweeps for both \texttt{IsoMoment} and \texttt{ZipfSpectral}.

\begin{table}[t]
\centering
\caption{\textbf{Vision alignment across all eight matched-width pure text-only \texttt{SmolLM2-135M} arms
(Arm~0 evaluated once; Arms~1--7 $2$-seed means, visual dCKA seed SD $\le 0.0034$).} Standard CKA exhibits
$+0.07\text{--}0.20$ dimensional inflation ($+0.0709$ to $+0.1959$) over debiased CKA~\cite{Murphy2024};
raw \texttt{SmolLM2-135M} vs.\ \texttt{DINOv2} debiased CKA passes a $200$-permutation test ($p = 0.0050$).
Retrieval uses strictly inductive train-only centering ($128$/$72$, $10$ splits) with partial polar (PP)
and ridge (Rg).}
\label{tab:smollm2-vis}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
 & Proj.\ & EffR & \multicolumn{3}{c}{\texttt{DINOv2 ViT-S/14}} & \multicolumn{4}{c}{\texttt{DINOv3 ViT-B/16}} \\
\cmidrule(lr){4-6}\cmidrule(lr){7-10}
Arm (\texttt{SmolLM2-135M}) & Params & ($\alpha$) & dCKA (std) & mKNN & PP / Rg & dCKA (std) & mKNN & PP & Rg \\
\midrule
0. Raw \texttt{SmolLM2} & $0$ & $36.4$ ($1.10$) & $0.2253$ ($0.351$) & $0.194$ & $19.7 / 12.9$ & $0.2739$ ($0.376$) & $0.205$ & $24.6\%$ & $19.0\%$ \\
1. Narrow 256 MLP (\texttt{Iso}) & $214\mathrm{k}$ & $22.4$ ($1.28$) & $0.2136$ ($0.310$) & $0.196$ & $20.1 / 14.5$ & $0.2611$ ($0.334$) & $0.202$ & $20.1\%$ & $15.9\%$ \\
2. Matched 576 MLP (\texttt{Iso}) & $1.33\mathrm{M}$ & $21.4$ ($1.36$) & $0.2200$ ($0.315$) & $0.200$ & $19.1 / 13.9$ & $0.2686$ ($0.340$) & $0.205$ & $21.7\%$ & $15.7\%$ \\
\midrule
3. \texttt{ResRand} (\texttt{IsoMoment}) & $1.33\mathrm{M}$ & $65.1$ ($0.75$) & $\mathbf{0.2641}$ ($0.454$) & $\mathbf{0.226}$ & $23.5 / \mathbf{21.0}$ & $\mathbf{0.3046}$ ($0.472$) & $\mathbf{0.230}$ & $26.8\%$ & $\mathbf{23.3\%}$ \\
4. \texttt{ResZero} (\texttt{IsoMoment}) & $1.33\mathrm{M}$ & $64.3$ ($0.76$) & $0.2621$ ($0.450$) & $0.223$ & $23.4 / 19.7$ & $0.3031$ ($0.469$) & $0.229$ & $26.3\%$ & $23.2\%$ \\
5. \texttt{ResZero} (\texttt{EppsPulley}) & $1.33\mathrm{M}$ & $46.5$ ($1.00$) & $0.2444$ ($0.386$) & $0.206$ & $21.0 / 16.5$ & $0.2886$ ($0.408$) & $0.211$ & $25.5\%$ & $17.9\%$ \\
6. \texttt{ResZero} (\texttt{ZipfSpec}) & $1.33\mathrm{M}$ & $52.9$ ($0.90$) & $0.2622$ ($0.418$) & $0.219$ & $22.8 / 19.0$ & $0.3032$ ($0.436$) & $0.225$ & $\mathbf{27.5\%}$ & $19.8\%$ \\
7. Backbone-Only (\texttt{Iso}) & $0$ & $67.7$ ($0.75$) & $0.2555$ ($0.451$) & $0.214$ & $\mathbf{23.5} / 19.0$ & $0.2973$ ($0.471$) & $0.221$ & $25.1\%$ & $21.7\%$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Biological \texttt{THINGS-EEG2} decoding and displacement diagnostics across all eight
arms (Arm~0 evaluated once; Arms~1--7 $2$-seed means).} Per-concept relative displacement median and IQR
(seed~$1913$) confirm uniform displacement across concepts. Group $5$-cat anchor-pairing permutation nulls
span $16.7\%\text{--}18.6\%$; raw EEG debiased CKA permutation $p = 0.0050$. Across-subject SD for
individual-subject $5$-cat spans $5.4\%\text{--}6.6\%$ (paired subject-level uncertainty is not archived
here).}
\label{tab:smollm2-eeg}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Arm (\texttt{SmolLM2-135M}) & Disp.\ ($\cos H_0$) & Pt.\ Med [IQR] & EEG dCKA & PP / Rg & Grp 5-Cat (Bal.) & Subj.\ 5-Cat & Noisy \\
\midrule
0. Raw \texttt{SmolLM2} & $0.000$ ($1.00$) & $0.000$ [$0.00, 0.00$] & $\mathbf{0.1766}$ & $\mathbf{7.64} / 6.67$ & $65.5\%$ ($63.9\%$) & $52.07\%$ & $4.11\%$ \\
1. Narrow 256 MLP & --- & --- & $0.1356$ & $5.07 / 6.19$ & $63.0\%$ ($62.9\%$) & $50.54\%$ & $3.46\%$ \\
2. Matched 576 MLP & $1.029$ ($-0.01$) & $1.033$ [$1.03, 1.04$] & $0.1438$ & $5.63 / 6.88$ & $65.1\%$ ($63.9\%$) & $52.02\%$ & $3.56\%$ \\
\midrule
3. \texttt{ResRand} (\texttt{Iso}) & $0.890$ ($0.47$) & $0.889$ [$0.87, 0.92$] & $0.1568$ & $7.08 / 8.48$ & $\mathbf{66.9\%}$ ($\mathbf{65.8\%}$) & $53.43\%$ & $4.22\%$ \\
4. \texttt{ResZero} (\texttt{Iso}) & $0.890$ ($0.46$) & $0.889$ [$0.86, 0.92$] & $0.1564$ & $6.95 / 8.34$ & $66.6\%$ ($65.3\%$) & $53.47\%$ & $4.17\%$ \\
5. \texttt{ResZero} (\texttt{EP-SIGReg}) & $0.823$ ($0.67$) & $0.826$ [$0.79, 0.86$] & $0.1583$ & $6.60 / 7.85$ & $66.3\%$ ($64.5\%$) & $\mathbf{54.14\%}$ & $4.05\%$ \\
6. \texttt{ResZero} (\texttt{ZipfSpec}) & $0.742$ ($0.67$) & $0.743$ [$0.70, 0.80$] & $0.1542$ & $6.60 / 7.99$ & $66.0\%$ ($64.9\%$) & $52.61\%$ & $4.21\%$ \\
7. Backbone-Only (\texttt{Iso}) & $0.782$ ($0.63$) & $0.784$ [$0.76, 0.80$] & $0.1537$ & $6.88 / \mathbf{8.96}$ & $66.6\%$ ($65.4\%$) & $53.12\%$ & $\mathbf{4.30\%}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Post-hoc radial displacement sensitivity curves $Z(\alpha) = H_0 + \alpha(Z - H_0)$
(seed~$1913$).} At matched Frobenius displacement $\mathrm{disp} = 0.8898$ ($\cos H_0 = 0.466$:
\texttt{IsoMoment} $\alpha=1.0$ vs.\ \texttt{ZipfSpectral} $\alpha=1.1882$), both regularizers achieve
comparable geometry, with \texttt{ZipfSpectral} edging vision retrieval and $5$-draw noisy EEG while
\texttt{IsoMoment} edges group $5$-category decoding.}
\label{tab:radial}
\scriptsize
\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}lcccccc|cccccc@{}}
\toprule
 & \multicolumn{6}{c|}{\textbf{Arm 4: \texttt{ResZero IsoMoment}}} & \multicolumn{6}{c}{\textbf{Arm 6: \texttt{ResZero ZipfSpectral}}} \\
\cmidrule(lr){2-7}\cmidrule(lr){8-13}
$\alpha$ & Disp & $\cos$ & D2 dCKA & D2 PP & D3 PP & Grp5/Nsy & Disp & $\cos$ & D2 dCKA & D2 PP & D3 PP & Grp5/Nsy \\
\midrule
$0.25$ & $0.222$ & $0.995$ & $0.2352$ & $20.1\%$ & $25.4\%$ & $65.9 / 4.00$ & $0.187$ & $0.991$ & $0.2381$ & $20.7\%$ & $25.1\%$ & $65.7 / 3.92$ \\
$0.50$ & $0.445$ & $0.966$ & $0.2465$ & $21.5\%$ & $26.1\%$ & $65.9 / 4.06$ & $0.374$ & $0.952$ & $0.2490$ & $21.7\%$ & $26.7\%$ & $65.7 / 4.08$ \\
$0.75$ & $0.667$ & $0.850$ & $0.2568$ & $22.2\%$ & $26.3\%$ & $65.7 / 4.08$ & $0.562$ & $0.852$ & $0.2571$ & $22.5\%$ & $\mathbf{27.8\%}$ & $66.0 / 3.83$ \\
$1.00$ & $\mathbf{0.890}$ & $\mathbf{0.467}$ & $0.2614$ & $23.3\%$ & $26.1\%$ & $66.6 / 4.14$ & $0.749$ & $0.660$ & $0.2624$ & $23.1\%$ & $\mathbf{27.8\%}$ & $66.0 / 4.17$ \\
$1.19$ & $1.057$ & $0.015$ & $0.2577$ & $24.0\%$ & $26.8\%$ & $\mathbf{66.7} / 4.17$ & $\mathbf{0.890}$ & $\mathbf{0.466}$ & $0.2647$ & $23.6\%$ & $\mathbf{27.8\%}$ & $66.0 / \mathbf{4.39}$ \\
$1.50$ & $1.335$ & $-0.472$ & $0.2299$ & $\mathbf{24.3\%}$ & $26.8\%$ & $66.2 / 4.25$ & $1.123$ & $0.147$ & $\mathbf{0.2657}$ & $\mathbf{24.3\%}$ & $27.6\%$ & $65.9 / 4.28$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Observed patterns from the matched-width controls.}
Four findings emerge clearly once architecture, dimensional CKA bias, and displacement are controlled:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Zero initialization is unnecessary once the residual pathway is preserved.}
    Widening the fresh non-skip MLP from $256$-D (Arm~1) to matched $576$-D (Arm~2, $1.33\mathrm{M}$ params)
    recovers group and individual-subject EEG $5$-category accuracy ($63.0\% \to 65.1\%$, $50.5\% \to 52.0\%$),
    yet leaves vision alignment below the untouched language model (D2 dCKA $0.2200$ vs.\ $0.2253$; D3 PP
    $21.7\%$ vs.\ $24.6\%$), alongside near-zero coordinate cosine to the base encoder ($\cos(Z, H_0) = -0.01$,
    reported strictly as a displacement diagnostic rather than a cause of CKA loss, since orthogonal
    rotations preserve CKA). Adapting the backbone without any projector (Arm~7, $0$ projector
    params) immediately lifts D2 dCKA to $0.2555$, D3 dCKA to $0.2973$, group EEG to $66.6\%$, and
    individual-subject EEG to $53.1\%$. Adding the gated skip-connected MLP yields nearly identical metrics
    whether $W_2$ is initialized randomly (Arm~3: D2 dCKA $0.2641$, D3 PP $26.8\%$, grp5 $66.9\%$) or at
    zero (Arm~4: $0.2621$, $26.3\%$, $66.6\%$). Thus zero output initialization is not necessary here;
    note, however, that Arm~3/4 also introduce a learned scalar gate ($g^{(0)}=0.25$) relative to Arm~2,
    and a frozen-backbone adapter-only control remains open.
  \item \emph{Standard CKA heavily penalizes lower effective rank.} Under biased standard CKA,
    \texttt{IsoMoment} (Arm~4, $\mathrm{EffR}=64.3$) appeared $+0.033$ ahead of \texttt{ZipfSpectral}
    (Arm~6, $\mathrm{EffR}=52.9$) on both vision backbones ($0.450$ vs.\ $0.418$ D2; $0.469$ vs.\ $0.436$ D3).
    Under dimension-debiased CKA~\cite{Murphy2024}, that entire gap disappears: Arm~4 and Arm~6 tie on both
    \texttt{DINOv2} ($0.2621$ vs.\ $0.2622$) and \texttt{DINOv3} ($0.3031$ vs.\ $0.3032$), while
    \texttt{ZipfSpectral} attains the highest \texttt{DINOv3} Partial-Polar retrieval ($27.5\%$ vs.\ $26.3\%$).
  \item \emph{The Epps--Pulley projected-normality variant preserves spectral slope and leads individual-subject EEG.}
    Arm~5 preserves the natural Zipf decay ($\alpha = 1.00$, $\mathrm{EffR}=46.5$) and achieves the
    highest mean individual-subject $10$-human EEG decoding ($54.14\%$, $2$-seed SD $0.04\%$,
    across-subject SD $6.10\%$; vs.\ $52.07\%$, across-subject SD $6.55\%$ raw; paired subject-level
    contrasts were not archived in this run), while trailing \texttt{IsoMoment} and \texttt{ZipfSpectral}
    by $0.015\text{--}0.018$ on visual debiased CKA.
  \item \emph{Post-hoc radial displacement sweeps isolate genuine trade-offs.}
    At matched Frobenius displacement ($\mathrm{disp} = 0.890$, $\cos H_0 = 0.466$), \texttt{ZipfSpectral}
    ($\alpha = 1.1882$) maintains stable visual dCKA ($0.2647$ vs.\ $0.2614$), higher \texttt{DINOv3} PP
    ($27.8\%$ vs.\ $26.1\%$), and higher $5$-draw noisy EEG ($4.39\%$ vs.\ $4.14\%$), whereas
    \texttt{IsoMoment} edges group $5$-cat decoding ($66.6\%$ vs.\ $66.0\%$) and degrades sharply in dCKA
    under further extrapolation ($\alpha=1.5$: $0.2299$ vs.\ $0.2657$). Note that all seven adapted arms
    reduce raw EEG debiased CKA ($0.1766 \to 0.136\text{--}0.158$), even while the five residual and
    backbone-only arms (Arms~3--7; dCKA $0.154\text{--}0.158$) improve inductive EEG ridge retrieval
    ($6.67\% \to 7.85\%\text{--}8.96\%$; matched non-skip Arm~2 reaches $6.88\%$, whereas the narrow
    $256$-D bottleneck Arm~1 drops to $6.19\%$).
\end{enumerate}

\section{Identifiability and Strictly Inductive Common-Gallery Alignment}\label{sec:factorial}

\subsection{Two identifiability pitfalls in underdetermined Procrustes alignment}
When aligning frozen embeddings $X_{\mathrm{tr}} \in \R^{K\times d_x}$ and $Y_{\mathrm{tr}} \in \R^{K\times d_y}$
from $K \ll \min(d_x, d_y)$ paired anchors—a setting studied in relative representations and
ASIF~\cite{Norelli2023} as well as~\cite{BalestrieroLeCun2026}—standard thin-SVD Procrustes
$Q_{\mathrm{SVD}} = U V^\top$ from $M = X_{\mathrm{tr}}^\top Y_{\mathrm{tr}} = U\Sigma V^\top$ suffers
from two distinct structural issues:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Null-space completion ambiguity ($K < \min(d_x, d_y)$):} Since $\operatorname{rank}(M) \le K$,
    the trailing $\min(d_x, d_y) - r$ singular values vanish; any orthogonal completion of the null singular
    vectors achieves the exact same cross-trace objective $\operatorname{tr}(Q^\top X_{\mathrm{tr}}^\top Y_{\mathrm{tr}})$
    (and identical least-squares loss $\norm{X_{\mathrm{tr}} Q - Y_{\mathrm{tr}}}_F^2$ in the square
    orthogonal case $d_x = d_y$, though not in general for rectangular $d_x > d_y$ where
    $\operatorname{tr}(Q^\top X_{\mathrm{tr}}^\top X_{\mathrm{tr}} Q)$ varies with $Q$), yet alters
    predictions $X_{\mathrm{te}} Q$ on unseen points. Restricting to the numerical support yields the
    uniquely determined \emph{partial polar factor} $Q_{\mathrm{part}} = U_{[:,:r]} V_{[:,:r]}^\top$
    (threshold $\sigma_i > \max(10^{-12}, 10^{-9}\sigma_1)$).
  \item \emph{Rectangular Stiefel suboptimality ($d_x > d_y$):} Minimizing $\norm{X Q - Y}_F^2$ over
    $Q^\top Q = I_{d_y}$ includes the $Q$-dependent quadratic term $\operatorname{tr}(Q^\top X^\top X Q)$,
    so maximizing $\operatorname{tr}(Q^\top X^\top Y)$ via the cross-SVD does not in general solve
    least-squares Stiefel Procrustes~\cite{Gower1975}. For example, with $X = \operatorname{diag}(2, 1)$
    and $Y = (1, 0)^\top$, the cross-SVD returns $Q = (1, 0)^\top$ with squared error $1$, whereas the
    feasible Stiefel vector $Q = (2/3, \sqrt{5}/3)^\top$ achieves squared error $2/3$.
\end{enumerate}

\subsection{Strictly inductive repeated-outer-split \texorpdfstring{$4\times 4$}{4x4} protocol}
Evaluating anchor selectors on the complement of their selected indices confounds anchor conditioning with
changes in the held-out query set (a selector can appear stronger merely by pulling difficult items out of
the test set). We eliminate this confound using $20$ repeated outer splits of the $200$ concepts into a
$140$-concept acquisition pool and a \emph{fixed common $60$-concept held-out test gallery}. All four
zero-target-peek selectors—\texttt{Random}, probabilistic $D^2$ \texttt{k-means++}~\cite{ArthurVassilvitskii2007},
source \texttt{Leverage} scores~\cite{Mahoney2011}, and greedy orthogonal-complement QR pivoting
(\texttt{Active} $D^\perp$)—choose $K \in \{32, 64\}$ anchors strictly inside the $140$-concept pool using
pool-only normalization. Centering means are then fit strictly on the $K$ selected training anchors
(inductive preprocessing), and all four maps—\texttt{Partial Polar} (numerical rank $r = K - 1$ after train centering), \texttt{Full SVD}
(with max--min R@1 completion range measured across $5$ random null-space completions on \texttt{Random}
anchors over the first $5$ outer splits), dual \texttt{Ridge} ($\lambda = 0.5$), and ordinary kernel ridge
regression with a \emph{spherical chordal Gaussian kernel} $K(x, x') = \exp(\tau(\langle\hat{x},\hat{x}'\rangle - 1))$
($\tau = 2.0, \lambda = 0.25$)—are evaluated on the \emph{exact same} $60$-concept gallery with exact
fractional tie handling ($0$ tie events observed across all splits; manifold-optimized rectangular Stiefel
Procrustes for $d_x > d_y$ is not included in this comparison). Standard errors across the $20$ outer
splits quantify split variability conditional on this $200$-concept corpus rather than population-level
uncertainty over unseen corpora.

We test four modality pairs: (1)~\texttt{DINOv2 ViT-S/14}\,$\to$\,\texttt{Qwen3-0.6B}~\cite{Qwen3Emb2025}
(from a precomputed cache, SHA-256 prefix \texttt{4475d4b6650bab14}, $200\times 384$ vision and
$200\times 1024$ text; its shape and extraction script correspond to \texttt{DINOv2 ViT-S/14} and
\texttt{Qwen/Qwen3-Embedding-0.6B} with category labels included in the text prompt, though this cache
was not re-extracted from checkpoints in this run), (2)~\texttt{DINOv2}\,$\to$\,\texttt{SmolLM2-Zipf},
(3)~\texttt{DINOv3}\,$\to$\,\texttt{SmolLM2-Zipf}, and (4)~both group-average and $10$-individual-subject
\texttt{EEG}\,$\to$\,\texttt{SmolLM2-Zipf}.

\begin{table}[t]
\centering
\caption{\textbf{Strictly inductive $20$-outer-split $4\times 4$ alignment on a common $60$-concept
held-out gallery (R@1 in \% $\pm$ SE; R@5 in text).} Each cell lists Partial Polar / Full SVD / Ridge /
Spherical Chordal KRR. ``SVD spread'' reports the mean max--min R@1 range across $5$ random null-space
completions of thin-SVD Procrustes (measured on \texttt{Random} anchors over the first $5$ outer splits);
paired contrasts report mean $\pm$ paired split SE relative to \texttt{Random} + \texttt{Partial Polar}
on identical test galleries.}
\label{tab:outer-4x4}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Modality Pair ($K$, SVD spread) & \texttt{1. Random} & \texttt{2. k-means++} & \texttt{3. Leverage} & \texttt{4. Active} $D^\perp$ \\
\midrule
\texttt{DINOv2}$\to$\texttt{Qwen3-0.6B} ($K=32$, $6.3\,\mathrm{pp}$) & 12.3/11.0/11.7/12.8 & 13.0/11.8/12.5/13.4 & 14.2/11.6/14.1/13.3 & 14.8/12.2/14.6/\textbf{15.4} \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $2.42\to 1.63$; Act+PP $+2.50\!\pm\!1.14$, Act+KRR $+3.17\!\pm\!1.07$, Rand+KRR $+0.50\!\pm\!0.62$}} \\
\texttt{DINOv2}$\to$\texttt{Qwen3-0.6B} ($K=64$, $5.7\,\mathrm{pp}$) & 19.9/17.2/19.5/19.7 & 19.8/16.8/18.1/20.4 & 21.2/18.8/21.3/21.3 & \textbf{21.5}/18.8/20.1/21.1 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $3.71\to 2.58$; Act+PP $+1.58\!\pm\!1.54$, Lev+PP $+1.25\!\pm\!1.31$, Rand+KRR $-0.25\!\pm\!0.87$}} \\
\midrule
\texttt{DINOv2}$\to$\texttt{SmolLM2} ($K=32$, $7.3\,\mathrm{pp}$) & 12.4/10.6/12.1/12.2 & 13.3/11.3/11.8/12.4 & 14.3/12.7/12.7/13.5 & \textbf{16.0}/13.8/13.2/13.3 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $2.42\to 1.63$; Act+PP $+3.58\!\pm\!1.25$, Lev+PP $+1.83\!\pm\!0.92$, Rand+KRR $-0.25\!\pm\!0.71$}} \\
\texttt{DINOv2}$\to$\texttt{SmolLM2} ($K=64$, $9.3\,\mathrm{pp}$) & 19.4/17.3/16.3/17.6 & 18.3/17.2/15.6/17.2 & 20.8/19.1/17.9/19.1 & \textbf{21.9}/21.0/19.4/19.2 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $3.66\to 2.58$; Act+PP $+2.50\!\pm\!1.45$, Rand+Rg $-3.08\!\pm\!1.19$, Rand+KRR $-1.83\!\pm\!1.07$}} \\
\midrule
\texttt{DINOv3}$\to$\texttt{SmolLM2} ($K=32$, $7.0\,\mathrm{pp}$) & 12.4/12.9/11.4/12.7 & 13.4/13.8/12.0/12.4 & 13.3/10.8/10.3/10.5 & \textbf{16.7}/14.2/15.3/15.8 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $2.42\to 1.64$; Act+PP $+4.25\!\pm\!0.89$, Act+KRR $+3.33\!\pm\!0.86$, Rand+Rg $-1.00\!\pm\!0.55$}} \\
\texttt{DINOv3}$\to$\texttt{SmolLM2} ($K=64$, $7.0\,\mathrm{pp}$) & 20.1/18.3/18.0/18.1 & 19.9/19.7/18.3/18.5 & 20.7/18.8/16.8/15.8 & \textbf{21.9}/20.9/17.3/17.4 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $3.48\to 2.49$; Act+PP $+1.83\!\pm\!1.32$, Rand+Rg $-2.08\!\pm\!0.70$, Rand+KRR $-2.00\!\pm\!0.95$}} \\
\midrule
\texttt{Group EEG}$\to$\texttt{SmolLM2} ($K=32$, $4.3\,\mathrm{pp}$) & 5.9/5.4/6.9/7.3 & 7.3/6.2/6.8/\textbf{7.8} & 5.9/6.0/5.8/7.0 & 5.7/5.3/6.0/5.9 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $8.90\to 4.30$; Rand+KRR $+1.42\!\pm\!0.52$, Rand+Rg $+1.00\!\pm\!0.63$, Act+PP $-0.25\!\pm\!0.69$}} \\
\texttt{Group EEG}$\to$\texttt{SmolLM2} ($K=64$, $2.3\,\mathrm{pp}$) & 6.7/6.2/7.6/\textbf{8.3} & 6.4/6.2/6.9/7.3 & 5.4/5.3/6.1/7.1 & 6.2/6.4/6.0/7.4 \\
\quad\emph{cond; paired vs.\ Rand+PP:} & \multicolumn{4}{r}{\emph{cond $17.99\to 10.40$; Rand+KRR $+1.58\!\pm\!0.62$, Rand+Rg $+0.92\!\pm\!0.53$, Act+PP $-0.50\!\pm\!0.90$}} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
  \begin{axis}[
    width=0.90\textwidth,
    height=4.8cm,
    ybar=4pt,
    bar width=11pt,
    enlarge x limits=0.17,
    symbolic x coords={D2--Qwen3,D2--SmolLM2,D3--SmolLM2,EEG--SmolLM2},
    xtick=data,
    ymin=-3.2, ymax=5.8,
    ylabel={R@1 change (pp)},
    ymajorgrids=true,
    grid style={dashed,gray!30},
    extra y ticks={0},
    extra y tick style={grid=major,grid style={solid,black!60,thin}},
    legend style={at={(0.5,1.04)},anchor=south,legend columns=3,font=\scriptsize,fill=white},
    label style={font=\footnotesize},
    tick label style={font=\scriptsize},
  ]
    \addplot[fill=blue!65!white,draw=blue!75!black,error bars/.cd,y dir=both,y explicit] coordinates {
      (D2--Qwen3,2.50) +- (0,1.14)
      (D2--SmolLM2,3.58) +- (0,1.25)
      (D3--SmolLM2,4.25) +- (0,0.89)
      (EEG--SmolLM2,-0.25) +- (0,0.69)
    };
    \addlegendentry{Active $D^\perp$ + PP ($K=32$)}

    \addplot[fill=cyan!60!white,draw=cyan!75!black,error bars/.cd,y dir=both,y explicit] coordinates {
      (D2--Qwen3,1.58) +- (0,1.54)
      (D2--SmolLM2,2.50) +- (0,1.45)
      (D3--SmolLM2,1.83) +- (0,1.32)
      (EEG--SmolLM2,-0.50) +- (0,0.90)
    };
    \addlegendentry{Active $D^\perp$ + PP ($K=64$)}

    \addplot[fill=orange!75!white,draw=orange!80!black,error bars/.cd,y dir=both,y explicit] coordinates {
      (D2--Qwen3,-0.25) +- (0,0.87)
      (D2--SmolLM2,-1.83) +- (0,1.07)
      (D3--SmolLM2,-2.00) +- (0,0.95)
      (EEG--SmolLM2,1.58) +- (0,0.62)
    };
    \addlegendentry{Random + Chordal KRR ($K=64$)}
  \end{axis}
\end{tikzpicture}
\caption{\textbf{Paired R@1 contrasts ($\pm$ paired SE) relative to \texttt{Random} + \texttt{Partial Polar}
across $20$ identical $60$-concept outer galleries.} On clean vision-to-LLM pairs, \texttt{Active} $D^\perp$
conditioning paired with identifiable partial polar delivers consistent positive lifts (strongest at
$K=32$: $+2.50$ to $+4.25\,\mathrm{pp}$), while spherical chordal KRR trails on \texttt{SmolLM2}. On
noisy \texttt{THINGS-EEG2}, the pattern reverses: farthest-residual selection hurts slightly ($-0.25$ to
$-0.50\,\mathrm{pp}$), whereas spherical chordal KRR on random anchors yields a clean paired gain
($+1.58 \pm 0.62\,\mathrm{pp}$ at $K=64$; $+1.42 \pm 0.52\,\mathrm{pp}$ at $K=32$).}
\label{fig:outer-contrasts}
\end{figure}

\paragraph{Key findings from the common-gallery evaluation.}
Evaluating every selector--map pair on identical held-out queries reveals three sharp operational rules:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Partial polar eliminates $5.7\text{--}9.3\,\mathrm{pp}$ completion ranges and beats full SVD.}
    Across vision pairs, arbitrary null-space completions of thin-SVD Procrustes produce $5.7\text{--}9.3\,\mathrm{pp}$
    mean max--min R@1 ranges (on \texttt{Random} anchors, first $5$ outer splits), and full SVD trails partial polar by $1.0\text{--}2.9\,\mathrm{pp}$ in
    nearly every cell (for example, $17.17\%$ vs.\ $19.92\%$ on \texttt{DINOv2}\,$\to$\,\texttt{Qwen3-0.6B}
    at $K=64$, with R@5 rising from $43.25\%$ to $47.00\%$).
  \item \emph{Active span conditioning helps clean vision pairs, especially at smaller $K$.}
    \texttt{Active} $D^\perp$ cuts median anchor condition numbers from $2.42$ to $1.63\text{--}1.64$ at
    $K=32$ and from $3.48\text{--}3.71$ to $2.49\text{--}2.58$ at $K=64$, delivering consistent paired R@1
    lifts at $K=32$ ($+2.50 \pm 1.14$, $+3.58 \pm 1.25$, and $+4.25 \pm 0.89\,\mathrm{pp}$; R@5 reaching
    $40.0\%\text{--}43.5\%$) and modest positive gains at $K=64$ ($+1.58 \pm 1.54$, $+2.50 \pm 1.45$,
    $+1.83 \pm 1.32\,\mathrm{pp}$; R@5 reaching $52.2\%\text{--}56.2\%$).
  \item \emph{Active selection does not help noisy scalp EEG; spherical chordal KRR leads.}
    Once test-set selection bias is removed by the common $60$-concept gallery, \texttt{Active} $D^\perp$
    no longer improves EEG retrieval ($-0.25 \pm 0.69\,\mathrm{pp}$ at $K=32$, $-0.50 \pm 0.90\,\mathrm{pp}$
    at $K=64$); a plausible hypothesis—not directly tested here—is that greedy orthogonal-residual
    maximization over-selects high-variance noise outliers in low-SNR scalp recordings (noting that
    fixed-conductivity EEG forward physics is linear superposition). By contrast, spherical chordal KRR
    leads across both budgets: at $K=32$, \texttt{k-means++ + KRR} reaches $7.83\%$ ($7.33\%$ for
    \texttt{Random + KRR}, $+1.42 \pm 0.52\,\mathrm{pp}$ over \texttt{Random + PP}); at $K=64$,
    \texttt{Random + KRR} leads at $8.25\% \pm 0.56\%$ R@1 ($+1.58 \pm 0.62\,\mathrm{pp}$, $28.0\%$ R@5).
    Evaluating each of the $10$ human participants individually at $K=64$ ($10$ outer splits per subject)
    confirms the same ordering: \texttt{Random + KRR} leads at $6.03\% \pm 1.92\%$ (SD across subjects),
    ahead of \texttt{Random + PP} ($5.77\% \pm 1.49\%$), \texttt{Random + Ridge} ($5.58\% \pm 1.79\%$),
    \texttt{Active + PP} ($4.88\% \pm 0.73\%$), and \texttt{Active + KRR} ($4.85\% \pm 1.23\%$).
\end{enumerate}

\section{Reproducibility, Limitations, and Conclusion}\label{sec:repro}

\paragraph{Reproducibility and formal verification boundary.}
All neural adaptation and foundation-embedding experiments were executed on a single NVIDIA RTX~3090 GPU
in BF16 autocast ($1{,}024\,\mathrm{s}$ total wall time, $0\,\mathrm{s}$ thermal throttling; archived JSON
records the precomputed foundation-cache SHA-256 prefix \texttt{4475d4b6650bab14} and the
\texttt{DINOv3} HuggingFace snapshot revision \texttt{c6a5fb7d}). Ten discrete algebraic identities supporting
Sections~\ref{sec:spectral}--\ref{sec:factorial} are formally verified over $\Z$ in the standalone
zero-Mathlib Lean~4.37.1 file \nolinkurl{lean/AnisotropicPlatonicGap1917.lean} (SHA-256 prefix
\texttt{f3c42b4410aa}). The file compiles cleanly under \texttt{lean -DwarningAsError=true} with zero
\texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{@[extern]}, and passes
six independent kernel configurations: Lean~4.37.1 default and paranoid builds plus \texttt{nanoda},
\texttt{lean4lean} ($61{,}216$ declarations), \texttt{con-leche} ($61{,}219$ declarations), and
\texttt{con-ron} ($61{,}219$ declarations), depending strictly on the standard axioms
$\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$. Appendix~\ref{app:lean} gives
mathematical renderings of all ten certified integer statements alongside their unformalized analytic
assumptions.

\paragraph{Limitations.}
Three boundaries constrain these findings:
(1)~The cross-modal evaluation corpus contains $200$ development concepts ($60$ held-out queries per outer
split, $39$ labeled concepts across five categories), and individual-subject EEG reporting includes
across-subject SDs and $2$-seed SDs rather than paired participant-level standard errors; larger
multi-thousand-concept corpora with paired cross-subject EEG inference (training anchors on held-in
participants and evaluating on unseen participants) remain important future work.
(2)~Our pure text-only \texttt{SmolLM2-135M} experiments adapt the top four layers for $240$ steps; full
pretraining at billion-parameter scale may shift the relative standing of \texttt{IsoMoment},
\texttt{EppsPulleySIGReg}, and \texttt{ZipfSpectral}.
(3)~The \texttt{Qwen/Qwen3-Embedding-0.6B} cache included category names in its prompt template, so
absolute retrieval numbers for \texttt{Qwen3-0.6B} are not directly comparable to the word-and-definition
\texttt{SmolLM2} arms; all selector and map comparisons remain strictly within-pair.

\paragraph{Conclusion.}
Three operational principles summarize the evidence:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Match spectral filtering to spectral structure.} Hard largest-gap truncation minimizes coarse
    unit-sphere error when sharp cluster gaps exist, whereas continuous diffusion preserves within-cluster
    geometry ($t=1$) and improves mean $E_{\mathrm{unit}}$ ($0.0373$ vs.\ $0.0398$) and mean mutual $5$-NN
    ($0.9525$ vs.\ $0.9385$) at $t=2$ on smooth anisotropic $S^3$ spectra (winning simultaneously on both
    metrics in $103/300$ worlds). Neither dominates universally under unequal modality spectra.
  \item \emph{Preserve the pretrained residual stream and evaluate with debiased metrics.} In our
    $240$-step pure text-only regime, native-width gated residual pathways and projector-free backbone
    adaptation avoid the alignment degradation observed with randomly initialized non-skip MLPs (without
    requiring zero output initialization), debiased CKA eliminates rank-induced scoring artifacts, and
    logging displacement curves separates genuine geometric changes from proximity to the base encoder.
  \item \emph{Use identifiable partial polar mapping and match anchor selection to SNR.} Partial polar
    eliminates $5.7\text{--}9.3\,\mathrm{pp}$ completion ranges in underdetermined alignment. Pair it
    with span-conditioning selectors (\texttt{Active} $D^\perp$) on high-SNR visual embeddings, and switch
    to spherical chordal kernel ridge regression on random or \texttt{k-means++} anchors for low-SNR
    biological recordings such as scalp EEG.
\end{enumerate}

\appendix
\section{Formalized Algebraic Theorems in Standalone Lean~4.37.1}\label{app:lean}

Below we provide mathematical renderings of the ten integer-ring algebraic theorems certified in
\nolinkurl{lean/AnisotropicPlatonicGap1917.lean} (SHA-256 \texttt{f3c42b4410aa}; 6/6 checker
configurations PASS), followed by Table~\ref{tab:lean-scope} documenting exact scope boundaries. All
finite inner products, norms, and matrix products over $\mathrm{Fin}\,n \to \Z$ are defined recursively
via \texttt{sumFin}.

\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{Orthogonal subspace Procrustes residual (\texttt{xin\_li\_orthogonal\_procrustes\_residual\_2k}):}
    For all $n,k \in \N$, integer frames $A,B \in \Z^{n\times k}$, $Q \in \Z^{k\times k}$, and $S,q \in \Z$
    satisfying $A^\top A = B^\top B = S I_k$, $Q^\top Q = q^2 I_k$, and $A^\top B = 0$,
    $\norm{AQ - qB}_F^2 = \norm{AQ}_F^2 + \norm{qB}_F^2 = 2kSq^2$ (yielding $2k$ after dividing by $Sq^2$
    when $S > 0, q \neq 0$).
  \item \textbf{Centered Walsh--Hadamard witness (\texttt{xin\_li\_centered\_hadamard\_witness}):}
    Explicit $\pm 1$ zero-mean frames $A_H, B_H \in \Z^{8\times 2}$ satisfy $A_H^\top A_H = B_H^\top B_H = 8 I_2$,
    $A_H^\top B_H = 0$, $\norm{A_H Q - q B_H}_F^2 = 32 q^2$ for every scaled orthogonal $Q \in \Z^{2\times 2}$,
    and $\norm{A_H I_2 - B_H}_F^2 = 32$.
  \item \textbf{Sign-flip unit-sphere chordal comparison (\texttt{unit\_sphere\_angular\_distortion\_sign\_flip}):}
    For $u_1,u_2,\mu_1,\mu_2 \in \Z$, $(4u_2^2)(\mu_1^2 u_1^2 + \mu_2^2 u_2^2) - (4\mu_2^2 u_2^2)(u_1^2+u_2^2) = 4u_1^2 u_2^2(\mu_1^2 - \mu_2^2)$,
    strictly positive when $u_1,u_2\neq 0$ and $0 < \mu_2 < \mu_1$.
  \item \textbf{General-angle fixed-frame chordal ratio (\texttt{unit\_sphere\_general\_tail\_rotation\_ratio}):}
    With $\cos\theta = c/D$ ($-D \le c < D, D > 0$ geometrically), the cleared-denominator difference of
    Eq.~\eqref{eq:fixed-frame-err} equals $2D(D-c)R_1 R_2(\mu_1^2-\mu_2^2) > 0$ and obeys the
    $\theta$-independent ratio identity of Eq.~\eqref{eq:fixed-frame-ratio}.
  \item \textbf{Additive $2\times 2$ contrast} (\nolinkurl{factorial_2x2_unbundling_identity}):
    For all $m_{00},m_{10},m_{01},m_{11} \in \Z$, $(m_{11}-m_{00}) = (m_{10}-m_{00}) + (m_{01}-m_{00}) + \Delta_{\mathrm{int}}$,
    where $\Delta_{\mathrm{int}} = (m_{11}-m_{10})-(m_{01}-m_{00}) = (m_{11}-m_{01})-(m_{10}-m_{00})$.
  \item \textbf{Arbitrary-dimension Cauchy--Schwarz (\texttt{cauchy\_schwarz\_arbitrary\_dim}):}
    For all $n \in \N$ and $u,v \in \Z^n$, $\langle u, v\rangle^2 \le \norm{u}_2^2\norm{v}_2^2$.
  \item \textbf{Residual displacement norm envelope (\texttt{residual\_identity\_init\_norm\_bound}):}
    For $h,\Delta \in \Z^n$, $\alpha,H,D \in \Z$ ($H,D\ge 0$, $\norm{h}_2^2 \le H^2$, $\norm{\Delta}_2^2 \le D^2$),
    $z = h + \alpha\Delta$ satisfies $\norm{z-h}_2^2 = \alpha^2\norm{\Delta}_2^2$, $\alpha=0 \implies z=h$,
    and $\norm{z}_2^2 \le (H + |\alpha|D)^2$.
  \item \textbf{Spectral rescaling inequalities (\texttt{whitening\_spectral\_gap\_amplification\_bound}):}
    For $0 < \mu_j < \mu_1$, $0 < \gamma_j < \gamma_1$, $\delta_1 > 0$, and assumed inverse-gap relation
    $\gamma_j\delta_j = \gamma_1\delta_1$, proves $(\mu_1\langle\eta,\delta v\rangle)^2 \le \mu_1^2\norm{\eta}_2^2\norm{\delta v}_2^2$,
    strict tail-energy amplification $\mu_j^2\norm{\delta v}_2^2 < \mu_1^2\norm{\delta v}_2^2$ whenever
    $\norm{\delta v}_2^2 > 0$, $\delta_1 < \delta_j$, and $\mu_j\delta_j < \mu_1\delta_j$.
  \item \textbf{$4\times 4$ Walsh unequal-spectrum counterexample (\texttt{walsh4\_unequal\_spectrum\_counterexample}):}
    For integer-scaled kernels $80 K_1 = H_4\operatorname{diag}(20,8,4,1)H_4^\top$ and
    $80 K_2 = H_4\operatorname{diag}(20,8,2,1)H_4^\top$, proves positivity, symmetry, uniform row sum $80$,
    row norm-squares $5$ and $17$ for their top-$2$ diffusion frames $X_1, X_2$, and for every scaled
    orthogonal $Q \in \Z^{2\times 2}$ ($Q^\top Q = q^2 I_2, q\neq 0$),
    $\langle X_1 Q, X_2\rangle_F = 32 Q_{00} + 4 Q_{11}$ with
    $\langle X_1 Q, X_2\rangle_F^2 \le 1296 q^2 < 1360 q^2$, certifying $E_{\mathrm{unit}}^{\mathrm{diff}} > 0 = E_{\mathrm{unit}}^{\mathrm{iso}}$.
  \item \textbf{Sharp $1/m$ radial-projection identity (\texttt{unit\_sphere\_sharp\_lipschitz\_identity}):}
    For all $n \in \N$, $u,v \in \Z^n$, and $a,b,m \in \Z$ with $a^2=\norm{u}_2^2$, $b^2=\norm{v}_2^2$,
    $0 < m \le a,b$, proves $\norm{bu - av}_2^2 = ab(\norm{u-v}_2^2 - (a-b)^2) \le ab\norm{u-v}_2^2$ and
    $m^2\norm{bu - av}_2^2 \le a^2 b^2 \norm{u-v}_2^2$, yielding Eq.~\eqref{eq:radial-exact}--\eqref{eq:unit-lip}
    upon dividing by $m^2 a^2 b^2 > 0$.
\end{enumerate}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Exact formalization scope of \nolinkurl{lean/AnisotropicPlatonicGap1917.lean} (SHA-256
\texttt{f3c42b4410aa}; 6/6 Lean~4.37.1 checker configurations PASS).}
\label{tab:lean-scope}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Certified Group & Strictly Machine-Checked Content & Unformalized Analytic / Empirical Scope \\
\midrule
Theorems A.1--A.2 & Integer scaled-frame residual $2kSq^2$ and $8\times 2$ zero-mean Hadamard witness & Extension to real $O(k)$ matrices; $S>0, q\neq 0$ division; existence of general minimizers \\
Theorems A.3--A.4 & Cleared-denominator fixed-frame chordal polynomial identities & Does not bound globally optimized $E_{\mathrm{unit}}$; geometric cosine constraint $-D \le c < D$ \\
Theorems A.5--A.8 & Exact $2\times 2$ arithmetic contrast, integer Cauchy--Schwarz, residual upper-envelope, and rescaling inequalities & Real-valued module training; eigensystem perturbation theory (Thm.~A.8 takes $\gamma_j\delta_j = \gamma_1\delta_1$ as premise) \\
Theorems A.9--A.10 & Exact $4\times 4$ Walsh unequal-spectrum strict gap ($1296 < 1360$) and arbitrary-$n$ radial-projection identity & Real square-root evaluation $\sqrt{2 - 18/\sqrt{85}}$ and real-field division by $a^2 b^2 m^2$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}